\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathcal F}
\newcommand{\Lam}{\Lambda}
\newcommand{\norm}[1]{\lVert #1\rVert_1}
\newcommand{\eps}{\varepsilon}
\title[One-solutions for algebraically slice knots]{A direct construction of one-solutions for algebraically slice knots}
\author{Hyun Tark}
\hypersetup{pdftitle={A direct construction of one-solutions for algebraically slice knots},pdfauthor={Hyun Tark},pdfsubject={Knot concordance and the solvable filtration}}
\begin{document}
\raggedbottom
\begin{abstract}
We give a direct construction of a smooth integral one-solution for every algebraically slice knot. Consequently, the first half-integral and integral terms of the solvable filtration coincide, both smoothly and topologically. Our proof uses an integral resultant~identity and surface surgery in a filling of the original zero-surgery manifold, without changing its boundary. Combined with known obstructions, this equality distinguishes ordinary from homology-ribbon one-solvability and disproves the \((n)\)-solvable Kauffman conjecture at \(n=0\). We also obtain an explicit upper bound on the second Betti number of the constructed filling.
\end{abstract}
\maketitle

\section{Introduction}
The solvable filtration of Cochran, Orr and Teichner \cite{COT} interpolates between algebraic information about a knot and the existence of a slice disk. Its first terms are
\[
 \cdots\subseteq\F_{1.5}\subseteq\F_1\subseteq\F_{0.5}
 \subseteq\F_0\subseteq\mathcal C .
\]
A knot is in \(\F_0\) precisely when its Arf invariant vanishes, and in \(\F_{0.5}\) precisely when it is algebraically slice. The distinction between the two subsequent levels is geometric: a one-solution has both members of every geometric hyperbolic pair supported in the first derived subgroup of the filling group. Merely attaching handles along a metabolizer does not establish this condition.

Davis, Martin, Otto and Park proved that every genus-one algebraically slice knot is one-solvable and gave sufficient conditions in higher genus \cite[Theorems 3.2, 5.6 and 6.6]{DMOP}. For links, the corresponding half-step can be strict \cite{Otto}. We present a direct surface-surgery construction in the zero-surgery filling of a knot of arbitrary genus.

\begin{theorem}\label{thm:main}
Every algebraically slice knot in \(S^3\) admits a smooth integral one-solution. Consequently
\[
 \F_{0.5}=\F_1
\]
in the ordinary smooth solvable filtration of knots, and the analogous equality holds in the locally flat topological filtration.
\end{theorem}

Here an integral one-solution for \(K\) means a compact connected oriented smooth spin four-manifold \(W_1\) with boundary the zero-framed surgery \(M_K\), such that inclusion induces an isomorphism on integral first homology and \(H_2(W_1;\Z)\) has a basis of embedded oriented framed surfaces in geometric hyperbolic pairs. Both surfaces in each pair have fundamental group mapping to \(\pi_1(W_1)'\). The choice of basing at the one geometric intersection in each pair shows that the lifted equivariant intersections in the infinite cyclic cover are precisely hyperbolic. This supplies the ordinary one-solution in the sense of \cite[Definition 1.2 and Section 8]{COT}. The reverse inclusion follows from the filtration and the characterization of algebraic sliceness.

\subsection*{Consequences and scope}
The equality removes a potential layer of the ordinary knot-concordance filtration: no ordinary obstruction to one-solvability can distinguish an algebraically slice knot. The next quotient $\F_1/\F_{1.5}$, however, has infinite rank \cite{CHL}.

The strengthened notions that require boundary surjectivity on the Alexander module or on the fundamental group do not collapse with the ordinary one. As explained in Section~\ref{sec:consequences}, Park--Powell's examples yield infinitely many concordance classes represented by ordinary one-solvable knots admitting neither a homology-ribbon one-solution nor a zero-solvable derivative on any Seifert surface. An ordinary one-solution is not a slice disk exterior; no conclusion about ordinary sliceness or equality at higher steps is asserted.

\subsection*{Relation to the derivative construction}
A recent independent preprint of Memarzanjany \cite{Mem} states the same equality, as well as an equivalence involving a smooth homology concordance to a knot with a zero-solvable derivative in an integral homology sphere. That argument extends an integral endomorphism on the derivative lattice, realizes the extension by fusion bands, and uses paired infections to remove triple linking, Sato--Levine and Arf invariants. The proof here instead keeps the original boundary \(M_K\), works with lifted surfaces and their longitudes in a cyclic cover, and changes the interior by surface-neighborhood replacement. We use no result from \cite{Mem} in the proof. The two methods share the strategy of eliminating cubic and quadratic data by integral polynomial algebra, but use different algebraic identities and geometric constructions.

\subsection*{Proof roadmap}
The central difficulty is to control both the lifted longitudes and the spin data of the surfaces in the initial filling. The following four stages address this difficulty while leaving the outer zero-surgery boundary fixed.
\begin{enumerate}
\item \textbf{Initial filling (Section~\ref{sec:initial}).} Construct a spin filling with group $\Z$ and disjoint framed surfaces spanning a primitive half-basis. Extract a polynomial $f$ of augmentation one annihilating their exterior module.
\item \textbf{Algebraic correction (Sections~\ref{sec:resultant}--\ref{sec:formal}).} Use an integral resultant to find a reciprocal polynomial $q$ that controls a three-slot expression, even for nonmonic $f$. Replace the surfaces by signed parallel copies prescribed by $q$.
\item \textbf{Geometric correction (Section~\ref{sec:correction}).} Add local tori to cancel the resulting longitude relations, then transfer the residual rooted terms between surfaces.
\item \textbf{One-solution (Section~\ref{sec:finish}).} Choose complete disjoint cut systems with zero lifted longitude and bounding spin. Replace the surface neighborhoods by handlebodies times circles and construct embedded geometric hyperbolic pairs.
\end{enumerate}
The consequence is a filling of the original $M_K$, not a change of the boundary knot. The interior modifications need not preserve the boundary image on the Alexander module. Section~\ref{sec:bound} records an explicit complexity bound for the construction.

\section{The initial filling and its cyclic cover}\label{sec:initial}
Let \(F\) be a genus \(g\) Seifert surface for an algebraically slice knot \(K\). Choose a derivative \(D=D_1\sqcup\cdots\sqcup D_g\): its component classes form a basis of an integral Seifert metabolizer, and its complement in \(F\) is connected. This is possible by extending the primitive Lagrangian to a symplectic basis and realizing the basis by curves. In particular all pairwise linking numbers and the surface framings of the derivative vanish. Write \(M_D\) for zero surgery on the derivative link, \(X_D\) for its zero trace, and \(\Lam=\Z[t,t^{-1}]\).

Let \(C\) be the cobordism from \(M_K\) obtained by attaching the zero-framed derivative two-handles. Its outgoing boundary is
\[
 Y=M_D\mathbin{\#}(S^1\times S^2).
\]
Indeed, performing the derivative surgeries compresses the Seifert surface to a disk for \(K\) in \(M_D\), and its zero framing is the disk framing. Cap \(Y\) by
\[
 U=(-X_D)\mathbin{\natural}(S^1\times D^3),\qquad W=C\cup_Y U,
\]
where the orientations are chosen to identify the indicated boundary. With the usual incoming/outgoing convention this first glued filling has boundary $-M_K$; reverse its orientation to obtain the filling $W$ with boundary $M_K$. This reversal preserves spin, the fundamental group, the homology ranks, trivial group images and zero intersection numbers; choose ordinary intersection duals and normal signs thereafter with respect to the reversed orientation. The spin structure of the zero trace of \(K\) extends over \(W\). To verify this, read the spin structure on the full zero-framed trace of \(K\sqcup D\) first in the order with \(K\) attached first, then with \(D\) first. In the latter description, the spin on \(M_D\) extends over \(X_D\); either spin on the extra \(S^1\times S^2\) extends over \(S^1\times D^3\).

The reversed cobordism relative to \(Y\) also consists of two-handles, so the map from \(\pi_1(U)=\Z\) onto \(\pi_1(W)\) is surjective. In ordinary first homology, \(H_1(C)=\Z\) with generator the meridian of \(K\). The \(M_D\) meridians in \(Y\) die in \(H_1(C)\), where they are belt circles, and the generator of the extra summand maps to the meridian of \(K\). Consequently
\[
 H_1(M_K)\xrightarrow{\cong}H_1(W)=\Z,
 \qquad \pi_1(W)=\Z.
\]
The Euler characteristic of \(W\) is \(2g\). The pair sequence and Poincar\'e--Lefschetz duality give \(H_3(W)=0\), \(H_2(W)\) free of rank \(2g\), and an integral unimodular intersection form. Indeed, the boundary-to-filling first-homology isomorphism makes the map \(H_2(W)\to H_2(W,\partial W)\) an isomorphism: the adjacent boundary maps vanish by the dual first-homology condition. The vanishing of the relative first homology and duality show that the absolute second homology is free. The universal coefficient theorem identifies the relative group with \(\operatorname{Hom}(H_2(W),\Z)\).

In the simply connected trace part of \(U\), cap each handle core by a Seifert surface pushed into the ball. This gives closed oriented embedded surfaces individually representing the \(g\) standard trace classes. Since the surgery matrix of \(D\) is zero, their self-intersections and mutual algebraic intersections vanish. Remove each opposite-sign pair of intersections of distinct surfaces by tubing one surface along an arc on the other: the arc avoids the other intersection points, and the tube lies in a small normal neighborhood disjoint from the remaining sheets. Keep the tubing in the simply connected trace part. This yields pairwise disjoint embedded framed surfaces \(\Sigma_i\) with trivial fundamental group image in \(W\). Each class is unchanged. They span a primitive half-rank subgroup of \(H_2(W)\), since \(H_2(U)\to H_2(W)\) is injective with free cokernel by the relative two-handle description.

Let \(Z\) be the exterior of the surfaces and use superscript \(\infty\) for pullbacks of the infinite cyclic cover of \(W\). This cover of \(W\) is simply connected. Choose lifts \(\widetilde\Sigma_i\) and put
\[
 P=\bigoplus_{i=1}^g\Lam\mu_i .
\]
The \(\mu_i\) are oriented meridian labels. For a compact integral two-chain \(A\) upstairs with boundary disjoint from the lifts define the intersection column
\[
 I(A)=\sum_{i,n}(A\cdot t^n\widetilde\Sigma_i)t^n\mu_i,
 \qquad R=I(H_2(W^\infty))\subset P.
\]
Thus \(I(tA)=tI(A)\). Excision for the normal disk bundles and the pair sequence identify
\[
 H_1(Z^\infty;\Z)=P/R,
\]
since \(H_1(W^\infty)=0\). The homology class of a loop upstairs is the column of any bounding two-chain, read modulo \(R\). The ordinary intersection map onto the meridian labels is surjective by primitivity and unimodularity. The ordinary sequence similarly gives \(H_1(Z)\cong H_1(W)\).

\begin{lemma}\label{lem:f}
There is a polynomial \(f\in\Z[t]\) such that
\[
 f(1)=1,\qquad fP\subset R.
\]
\end{lemma}
\begin{proof}
The cyclic covering exact sequence and \(H_1(W^\infty)=0\) give a surjection \(H_2(W^\infty)\to H_2(W)\). Choose preimages of ordinary intersection dual classes for the primitive subgroup spanned by the surfaces. Their intersection columns form a square Laurent matrix whose value at \(1\) is the identity. Take the determinant and clear negative powers by multiplication by a monomial. The adjugate identity proves the required containment. The genus-zero case is already covered by the unknot.
\end{proof}

\section{The integral three-slot identity}\label{sec:resultant}
For a Laurent polynomial \(a\) put \(a^\#(t)=a(t^{-1})\). Work in the ring
\[
 \mathcal R=\Z[x^{\pm1},y^{\pm1},z^{\pm1}]/(xyz-1).
\]
The following identity is the only polynomial input. Its third variable is important: it records simultaneous translation of the three slots of a tensor, not a separate action on an exterior power.

\begin{lemma}\label{lem:resultant}
If \(f\in\Z[t]\) has \(f(1)=1\), there is \(q\in\Z[t,t^{-1}]\) with \(q^\#=q\) and \(q(1)=1\) such that
\begin{equation}\label{eq:R1}
 q(x)q(y)q(z)\in (f(x)q(x), f(y)q(y), f(z)q(z))\subset\mathcal R.
\end{equation}
\end{lemma}
\begin{proof}
If \(f=1\), take \(q=1\). Otherwise let \(N\ge\deg f\) and put
\[
 H(x,y)=f(x)(y-1)^N+f(y)(x-1)^N,
 \quad b(x,z)=(xz)^N H(x,(xz)^{-1}).
\]
Then \(b\in\Z[x,z]\) has degree at most \(N\) in \(z\), and \(b(1,z)=(1-z)^N\) has degree \(N\). Define the ordinary resultant
\[
 p(x)=\operatorname{Res}_z(f(z),b(x,z)).
\]
There is no leading-coefficient assumption on \(f\). Specialization of the fixed-size Sylvester determinant gives
\[
 p(1)=\operatorname{Res}_z(f(z),(1-z)^N)=f(1)^N=1.
\]
The factor from the leading coefficient in the usual root-product expression is already included in this resultant formula. The Sylvester adjugate expresses \(p\) as \(u f(z)+v b(x,z)\) with integral polynomial \(u,v\): use the coefficient map \((u,v)\mapsto uf+vb\) with respective \(z\)-degrees less than \(N,\deg f\) and apply its adjugate to the constant-coordinate vector.

Put \(q=p p^\#\). In \(\mathcal R/(f(z))\) the preceding identity and \(xyz=1\) yield \(q(x)=H r_1\) for some \(r_1\); interchanging \(x,y\) gives \(q(y)=H r_2\). In that quotient,
\[
 q(x)q(y)=f(x)(y-1)^Nq(x)r_2+
 f(y)(x-1)^Nq(y)r_1 .
\]
Lift to \(\mathcal R\) and multiply by \(q(z)\). The error term is a multiple of \(f(z)q(z)\), proving \eqref{eq:R1}.
\end{proof}

\section{Formal longitude and spin data}\label{sec:formal}
The next step packages the two types of compression data into a single expression: the lifted longitudes of the surface curves and their induced spin values. The three-slot identity will make this expression controllable by actual relations in the exterior module.

We use a graded-commutative algebra as notation for an elementary abelian-group calculation. Its degree-one symbols are \([v]\), for \(v\in P\), and \(\eta\), subject to
\[
 [u+v]=[u]+[v],\qquad 2\eta=0,\qquad \eta^3=0,
 \qquad [v]^2=\eta[v].
\]
As an abelian group in degree three, it has coordinates consisting of signed distinct triples of the basis labels \(t^n\mu_i\) over \(\Z\), distinct pairs multiplied by \(\eta\) over \(\Z/2\), and single labels multiplied by \(\eta^2\) over \(\Z/2\). To see that there are no additional relations, choose an ordering of all labels and sort a monomial, replacing repetitions by a factor of \(\eta\). Terms containing \(\eta\) are read modulo two. These reductions respect each displayed relation, including the square relation for sums by graded commutativity and \(k^2\equiv k\pmod 2\). Thus they provide the inverse of the coordinate map. We work in coinvariants by simultaneous translation of all labels, leaving \(\eta\) fixed.

A normal section on \(\Sigma_i\) defines its spin quadratic refinement \(Q_i\) of first homology modulo two, with bounding spin valued zero. Choose oriented symplectic basis circles \(a,b\) on each surface. Push them along the section on the chosen lift and choose compact bounding two-chains in \(W^\infty\). Denote their columns by \(\ell_i(a),\ell_i(b)\in P\). Extend the assignments additively to integral first homology. These are formal lifts of the actual longitude map to \(P/R\); changing the bounding chain changes a lift by a member of \(R\).

The total expression to be corrected is
\begin{equation}\label{eq:theta}
 \Theta=\sum_{i,(a,b)}[\mu_i]\bigl([\ell_i(a)]+\eta Q_i(a)\bigr)
                              \bigl([\ell_i(b)]+\eta Q_i(b)\bigr).
\end{equation}
An integral character \(h\in H^1(\Sigma_i;\Z)\) changing the section adds \(h\mu_i\) to the lift and \(h\bmod 2\) to the spin refinement. This follows from one turn of the normal frame changing the induced spin lift. Expression \eqref{eq:theta} is unchanged, because \([\mu_i]([\mu_i]+\eta)=0\). We may therefore normalize by removing the coefficient of the own root \(\mu_i\) from each longitude. Nonzero translates \(t^n\mu_i\) remain distinct labels.

\begin{lemma}\label{lem:parallel}
Replace each \(\Sigma_i\) by a connected disjoint framed surface whose chosen lift represents \(q(t)[\widetilde\Sigma_i]\). The new surfaces still have trivial fundamental group image in \(W\). Their exterior module is \(P/qR\), and formal longitude lifts may be chosen so that their expression \eqref{eq:theta} is obtained by substituting \([v]\mapsto[qv]\) on every label of the old expression, fixing \(\eta\).
\end{lemma}
\begin{proof}
Write \(q=\sum_n q_n t^n\). Take \(|q_n|\) small parallel copies of each \(\Sigma_i\), with orientation sign \(q_n\); prescribe the lift of each copy by its height \(n\). Join them into a connected surface using oriented tubes along a tree. The cover of the complement of the surfaces is connected, and paths connecting the designated lifts exist. Their projected one-dimensional cores can be chosen embedded and mutually disjoint, avoiding the other surfaces and finitely many specified pushed curves, by general position in dimension four. The tubes are narrow. As oriented connected sums they add no generators to the surface group beyond the summands up to conjugation. The resulting surfaces therefore have trivial fundamental group image, and because \(q(1)=1\) their downstairs homology classes are unchanged. Their normal Euler numbers remain zero.

In the chosen cover, the tubed surface differs from the signed sum of the parallel copies by boundaries of the solid tubes. For a compact closed chain the new column is \(q(t^{-1})I(A)=q(t)I(A)\). For a chain with boundary away from the solid tubes and normal push regions, the same assertion follows from the relative intersection identity: its intersection with the boundary of a three-chain equals, up to the orientation convention, the intersection of its boundary with that three-chain. In particular the relation submodule becomes exactly \(qR\).

We give the relative longitude check. In the original normal product chart put the parallel copies at distinct constant points of a tiny normal disk. Push all test circles in a common constant direction out beyond that tiny disk, still inside the chart. Choose the points with distinct coordinates transverse to the push direction. Thus the pushes miss every other parallel. For a reversed surface orientation reverse the complementary normal vector, keeping the push direction. The outlying parallel is joined to the original test loop by a strip outside the tiny disk. Choose the tube feet off these curves and keep the solid tubes away from their push traces and strips. Their cores can avoid these finitely many two-dimensional strips by general position. Thus the longitude comparisons follow by the preceding relative intersection identity, not by requiring the bounding chains themselves to avoid all solid tubes.

The normal sections of the connected sums can be prescribed on the old basis curves: each surface has zero normal Euler number, and first cohomology of a connected sum maps isomorphically to the direct sum on the punctured summands. The spin on a summand is inherited. Reversing the orientations of its tangent and normal planes together does not change the bounding status of a circle, since the adapted frames differ by a constant change. A pushed curve of the copy at height \(n\) has formal longitude lift \(t^n q\ell_i(a)\), and similarly for \(b\), before adjustment of the orientation of the symplectic basis. Reverse one member of each pair for a negative copy. Its contribution to \eqref{eq:theta} then changes sign, including terms containing \(\eta\) since these have order two. Translate all three slots simultaneously by \(t^{-n}\), moving the height into the root. The signed sum of the translated roots is \(\sum_n q_n[t^{-n}\mu_i]=[q\mu_i]\). This proves the claimed formula.
\end{proof}

\begin{corollary}\label{cor:relation_terms}
After the replacements of Lemma \ref{lem:parallel}, the formal sum is a finite integral sum of terms \([r][u][v]\), where \(r\in qR\) and \(u,v\) are basis labels, allowing signs and repetitions.
\end{corollary}
\begin{proof}
For terms containing \(\eta\) use \(\eta[q\mu_i]=[q\mu_i]^2\) and \(\eta^2[q\mu_i]=[q\mu_i]^3\). Thus each summand is a product of three scaled labels, expanded additively where necessary. On the ordered tensor cube of \(P\), modulo simultaneous translation, let \(x,y,z\) translate the three slots respectively. Their product is the identity. Apply \eqref{eq:R1} there, obtaining sums with one slot in \(fqP\subset qR\). Only then apply the product map to the formal group, permute slots with signs, and expand the other entries. No separate slot action on a symmetric or exterior quotient is assumed.
\end{proof}

\section{Local geometric corrections}\label{sec:correction}
For the remainder write \(Z\) for the current surface exterior and \(E=H_1(Z^\infty)=P/qR\). All the corrections in this section preserve the lifted surface classes and the presentation of \(E\), with the same map from the outer boundary. A formal lift on a newly added curve can be any representative of its actual longitude in \(E\). We first kill the total expression in translation coinvariants, and then redistribute the remaining coefficients so that the expression vanishes on each individual surface.

\begin{lemma}\label{lem:torus}
For any root \(\mu_i\), any \(e\in E\) and either \(\eps\in\Z/2\), a genus may be added to \(\Sigma_i\) so that the new symplectic pair satisfies
\[
 (\ell(a)\bmod qR,Q(a))=(0,0),\qquad
 (\ell(b)\bmod qR,Q(b))=(e,\eps).
\]
The old longitude and spin data, lifted surface classes, fundamental group triviality in \(W\), and outer marking are unchanged.
\end{lemma}
\begin{proof}
Represent \(e\) by a loop upstairs. Perturb its projection in the interior of \(Z\) to an embedded circle \(\gamma\) by general position, retaining its lift. It has height zero and hence dies in \(\pi_1(W)=\Z\). Since its oriented rank-three normal bundle is trivial, choose a tubular chart \(B^3\times\gamma\). Insert the separate torus
\[
 T=\partial D^2\times\gamma,\qquad V=D^2\times\gamma\subset B^3\times\gamma,
\]
with \(D^2\) a small equatorial disk in the open ball. Use the constant normal push direction transverse to that disk. The pushed waist and long circle have classes \(0,e\) before insertion. Both pushed curves and the old pushed curves are disjoint from every lifted solid torus \(V\), by choosing the chart off the old curves. The relative intersection identity with \(\partial V\) shows their bounding chains have zero intersection with every lift of \(T\). This verifies the new meridian coefficients without a collar approximation. The waist is spin bounding by its disk framing. The two homotopy classes of tubular framing along \(\gamma\) differ by the nontrivial loop of \(SO(3)\), which maps to the nontrivial loop of \(SO(4)\) in the tangent four-frame. This toggles the spin on the long circle without changing its longitude or the waist spin.

Join \(T\) to the indicated surface by an oriented connected-sum tube at the designated lifts. It can be chosen off all specified pushed loops, with feet off the chosen basis curves. For each lift the difference between the connected surface and the sum of its pieces is the boundary of its solid tube with end disks. The relative intersection identity again gives zero extra column on every designated pushed loop. The inserted torus was zero in lifted homology because it bounds \(V\). Excision therefore gives the asserted unchanged module and marking. The surface group still dies in \(W\), since this is a connected sum of two surfaces whose group images die. Since its square is unchanged, a global section exists; the restriction of first cohomology to the two punctured pieces is an isomorphism, so we can prescribe the section windings independently on their basis curves. This preserves all the indicated spin and longitude values.
\end{proof}

\subsection{Killing the total expression}
For each term of Corollary \ref{cor:relation_terms}, move one of the two basis labels to the first position and translate it to its root \(\mu_i\), translating the other entries simultaneously. The term has the form \(\pm[\mu_i][r][v]\) with \(r\in qR\). Insert a torus by Lemma \ref{lem:torus}, prescribing the long circle to have actual class \(\overline v\) and bounding spin. Choose the formal waist lift \(\mp r\) and the long lift \(v\). The contribution is the negative of the term, including repeated labels. The total expression is now zero. Renormalize sections to remove the own-root coefficient from each chosen lift, without changing the total expression.

\subsection{Transferring between roots}
We must have zero at each root separately, not just zero in the sum of diagonal coinvariants. A nonempty finite set of labels has trivial translation stabilizer. In each singleton orbit there is one rooted coefficient, so it already vanishes. In a pair orbit the two rooted coefficients sum to zero modulo two; in a triple orbit the three signed rooted coefficients sum to zero integrally. Moving the root into the first position includes the permutation sign. We now realize a correction transferring a unit between two roots in either kind of orbit.

In a small interior ball of the exterior take a product chart \(B^3\times S^1\) around a small contractible circle. Form two tori from a positive Hopf pair of circles in \(B^3\) crossed with \(S^1\). Each bounds the product of a spanning disk with \(S^1\). Use sections transverse to those disks. Each pushed knot-direction circle links the other product solid once with the same sign, and the long circle directions can be chosen at points off the other spanning disk so their linking coefficients vanish. These assertions follow by intersection of the pushed circles with the corresponding three-dimensional solids. The knot directions have bounding spin. The choice of product framing around \(S^1\), as in Lemma \ref{lem:torus}, toggles both long-circle spins. If they are nonbounding, the local formal contributions are
\[
 \eta[u][v],\qquad \eta[v][u]
\]
at the two distinct labels \(u,v\). These realize a pair transfer without singleton terms.

For the triple transfer use bounding long-circle spins, place the fixed angular waist circles away from the bead angle, and insert the separate sphere \(\partial B^3\times\{s\}\), bounding the product ball \(B^3\times\{s\}\) at a fixed angle. Each long circle now links the sphere once with the same oriented sign; this is read by intersecting it with the ball. If the third label is \(w\), the formal contributions are
\[
 [u][v][w],\qquad [v][u][w],
\]
opposite after sorting the slots. The sphere has no basis curves and contributes no term at its own root. Reverse its orientation for the opposite transfer. In the product orientation the two knot-to-solid signs agree by symmetry of Hopf linking; the long-circle-to-ball signs also agree.

Connect these local components to the specified old surfaces by disjoint oriented connected-sum tubes, choosing the lift of each tube to give the correct label. In particular, if \(u,v\) (or \(w\)) are distinct translates of a single root, attach separate local components to that one global surface along separate tubes with their prescribed lifted endpoints. The projected core paths can be embedded disjointly off the old curves and the finitely many new push regions. All the local components bound in the chart, so the lifted homology classes do not change. Their fundamental groups die in \(W\), and the tree of connections adds no surface-group generators except those of the connected summands. The same solid-tube intersection identity as in Lemma \ref{lem:torus} shows that the only new longitude coefficients are those just computed. The normal section windings and induced spins on the connected-sum pieces can be prescribed by their direct-sum first cohomology. The same verification works if all three labels are distinct translates of one root. Thus these local operations realize the stated transfers with no other formal terms. Finitely many such transfers suffice to make the rooted expression zero at every root.

\section{Cut systems and construction of the one-solution}\label{sec:finish}
The preceding corrections leave each rooted expression zero. We explain why this is exactly the condition needed for a complete system of compression curves, including integral primitiveness and the spin condition.

\begin{lemma}\label{lem:cuts}
Each corrected surface admits a complete system of disjoint oriented compression curves such that their formal longitude lifts vanish and their induced spins are bounding. We may further add tori without changing the zero expression in obtaining the system.
\end{lemma}
\begin{proof}
At the root of one surface let \(P'\) be the free abelian span of the finitely many other labels appearing in its formal longitude lifts. Make the additive map \(\ell:H_1(\Sigma;\Z)\to P'\) onto by adding a torus of Lemma \ref{lem:torus} for each basis generator of \(P'\), with zero waist lift and that generator as long lift, both spins bounding. These pairs contribute zero to the expression. All own-root coefficients are zero.

The distinct-triple coefficients give
\[
 \sum_j\ell(a_j)\wedge \ell(b_j)=0\in\bigwedge^2 P'.
\]
The singleton coefficient gives \(\operatorname{Arf}(Q)=\sum_j Q(a_j)Q(b_j)=0\). For each basis coordinate \(\chi\in (P')^*\), the pair coefficient is
\[
 \sum_j\bigl(A_j B_j+Q(a_j)B_j+Q(b_j)A_j\bigr)\bmod2,
 \quad (A_j,B_j)=(\chi\ell(a_j),\chi\ell(b_j))\bmod2.
\]
This is exactly \(Q(\operatorname{PD}(\ell^*\chi))\), since the signs in Poincar\'e duality do not matter modulo two. The distinct-triple equation says that the integral dual span \(L=\operatorname{PD}(\ell^*(P')^*)\) is isotropic, and the pair coefficients imply \(Q\) vanishes on it modulo two. Surjectivity of \(\ell\) ensures that \(L\) is primitive. Moreover, \(\ker\ell=L^\perp\).

Extend a basis of \(L\) to hyperbolic symplectic planes, using primitivity and unimodularity. Since the first vector in each such plane has spin zero, each plane has Arf invariant zero, regardless of the spin on its partner. The remaining symplectic complement has Arf invariant zero; it therefore has a singular Lagrangian over \(\Z/2\). Lift a symplectic basis realizing this Lagrangian to an integral symplectic basis, by the surjection of the integral symplectic group onto its mod-two reduction (for instance by lifting symplectic transvections). This supplies a primitive integral Lagrangian in the complement, with zero spin modulo two. Together with \(L\) it gives a complete primitive Lagrangian in \(L^\perp=\ker\ell\), on which \(Q\) vanishes. Realizing this integral symplectic basis change by a surface homeomorphism, smoothed if necessary, gives a complete disjoint cut system. Its pushed curves have zero actual longitude and bounding spin. 
\end{proof}

\subsection{Surface-neighborhood replacement}
Let the final genera be \(g_1,\ldots,g_g\), and let \(H_i\) be the handlebody whose meridians are the chosen cut circles of \(\Sigma_i\). Remove each \(\Sigma_i\times D^2\) and glue \(H_i\times S^1\) along \(\Sigma_i\times S^1\) using the chosen normal section. Call the resulting manifold \(W_1\). Its outer boundary is still \(M_K\). The spin on \(\Sigma_i\) extends over \(H_i\), since its complete meridian system has bounding spin. Either spin in the circle direction extends over the same circle; hence the exterior spin structures glue.

The boundary inclusion \(\Sigma_i\to H_i\) is surjective on fundamental groups, with kernel normally generated by the cut circles. Van Kampen shows that \(\pi_1(W_1)\) is the quotient of \(\pi_1(Z)\) by the normal closure of the corresponding pushed curves. These curves have height zero and vanish in \(E=H_1(Z^\infty)\), so they lie in \(\pi_1(Z)''\). Thus the marked metabelian quotient is unchanged. In particular \(H_1(M_K)\to H_1(W_1)\) is an isomorphism onto \(\Z\). All insertions preceding this replacement preserved \(H_1(Z)\cong H_1(W)\); they also preserved triviality of the surfaces in \(\pi_1(W)\), so all section-pushed circles and meridian circles have height zero.

The replacement changes the Euler characteristic by \(-\chi(\Sigma_i)\) for the \(i\)-th surface:
\[
 \chi(W_1)=2g-\sum_i(2-2g_i)=2\sum_i g_i .
\]
Here \(\chi(H_i\times S^1)=0\) and the gluing boundary has Euler characteristic zero. The same duality and first-homology argument as in Section \ref{sec:initial} gives
\[
 H_3(W_1)=0,\qquad H_2(W_1;\Z)\text{ free of rank }2\sum_i g_i,
\]
and its intersection form is unimodular.

\subsection{Geometric hyperbolic pairs}
Choose pairwise disjoint simple dual curves on each \(\partial H_i\) meeting the respective meridian cuts once and disjoint from all other meridian cuts. Push the dual curves slightly into the handlebody and form their products with \(S^1\). This gives pairwise disjoint framed tori \(T_{ij}\). The curves can be chosen disjointly from the meridian disks except for their designated points; a collar push along those intersections yields one transverse intersection of the pushed dual with its own meridian disk. Both directions of every torus have height zero, by the preceding marking.

For each meridian disk of \(H_i\) at a fixed circle angle choose an oriented mapped surface in \(Z^\infty\) that bounds its section-pushed cut circle. Such a surface exists since the loop is zero in first homology of the cover: it is a finite product of commutators there, which gives a map of a compact orientable surface with prescribed boundary. Project into \(Z\), using a collar of the prescribed loop at the boundary. General position relative to that collar gives an immersed oriented surface with only transverse double points, whose fundamental group has height zero. Glue it to the meridian disk at the indicated angle and smooth the collars. The resulting immersed dual meets its designated \(T_{ij}\) in one point and every other product torus in no points. The projected caps lie in the exterior and so cannot introduce extra intersections with product tori in the inserted neighborhoods.

We give the geometric resolution argument explicitly. At a double point of two such dual sheets (possibly of the same immersed surface), choose one as the guiding sheet. On its domain take an embedded path from the chosen preimage to its own single intersection with a fresh normal parallel of its product torus, avoiding the finitely many other double-point preimages and the protected intersections with the original tori. The path may end at the nearby point of the fresh parallel since the guiding sheet meets the original torus transversely once. A narrow tubular neighborhood along the embedded guiding arc misses all other sheets away from the designated endpoints. Take the tube in the punctured normal neighborhood of the guiding sheet. Delete a small disk on the other sheet at the double point and a disk on the fresh parallel at its intersection with the guiding sheet, and connect their boundaries by the normal tube along that arc. Orient the fresh torus with the sign for which the two endpoints have opposite intersection signs. The operation is an oriented connected sum of the sheet being modified with the fresh torus, even at a self-intersection, because the guiding preimage is distinct from the removed preimage. It removes the selected double point, and introduces no others: choose the tube in the small normal neighborhood along the guiding sheet, and choose the fresh parallel close enough that its only incidences with the current finite family are the intended ones. The original single designated incidences are retained. Every loop of the new domain maps to a product of conjugates of loops from the old surface and the added torus; all have height zero. Repetition terminates with mutually disjoint embedded dual surfaces whose intersection matrix with the tori is the identity.

As \(W_1\) is spin, each remaining dual has even self-intersection. To change a dual square by either sign of two, take one additional normal parallel of its own framed torus, orient it with the chosen sign, and resolve its single intersection with the dual by the oriented connected-sum smoothing. This preserves all designated incidences with the original tori and all disjointness conditions, and adds only height-zero loops. Continue until each dual has square zero. The oriented normal bundle is then trivial. We obtain geometric hyperbolic pairs of embedded oriented framed surfaces, each with fundamental group in the commutator subgroup. The intersection matrix is unimodular of full rank \(2\sum_i g_i\), so their classes are an integral basis of \(H_2(W_1;\Z)\). This completes the proof of Theorem \ref{thm:main}.

\begin{remark}[Boundary image]
The construction imposes no surjectivity hypothesis on \(\pi_1(M_K)\) or on its Alexander module. Indeed, relative columns of the original boundary are multiplied by \(q\) in \(P/qR\). Their image can remain proper even when the original columns generate \(P/R\). The construction is not a proof of a stronger homotopy-ribbon condition.
\end{remark}

\section{Consequences for concordance and ribbon-type solvability}\label{sec:consequences}
We separate the conclusions formal from the equality from those obtained using existing obstructions. The equality has the immediate quotient-level consequences
\[
 \F_{0.5}/\F_1=0,\qquad
 \mathcal C/\F_1\cong\mathcal C/\F_{0.5},\qquad
 \F_0/\F_1\cong\F_0/\F_{0.5}.
\]
In particular, an invariant that vanishes on all one-solvable knots necessarily vanishes on every algebraically slice knot. This does not say that every sliceness obstruction is algebraic: the groups $\F_1/\F_{1.5}$ in both smooth and topological concordance have infinite rank by Cochran, Harvey and Leidy \cite[Theorem 1.1]{CHL}. The theorem identifies this nontrivial quotient with $\F_{0.5}/\F_{1.5}$. It is thus the next half-step, rather than the ordinary first integral step, at which further distinctions among algebraically slice knots can appear in this filtration.

Let $\mathcal S$ denote the set of algebraically slice knots of Park and Powell \cite[Definition 6.13]{PP} for which the obstruction $\psi(K,P)$ is nonzero for every rational Blanchfield Lagrangian $P$. Recall their definition: a homology-ribbon one-solution is an ordinary one-solution $V$ for which
\[
 H_1(M_K;\Z[t,t^{-1}])\longrightarrow H_1(V;\Z[t,t^{-1}])
\]
is surjective. A homotopy-ribbon one-solution requires the corresponding fundamental group map to be surjective, which implies the displayed condition.

\begin{corollary}\label{cor:PP}
There are infinitely many concordance classes represented by smoothly one-solvable knots that have no homology-ribbon one-solution, no homotopy-ribbon one-solution, and no zero-solvable derivative on any Seifert surface. Such examples are not in the doubly solvable class $\mathcal F_{0.5,1}$ of \cite{PP}. Moreover, some examples are outside $\F_{1.5}$. In particular the \((n)\)-solvable Kauffman conjecture of Park and Powell \cite[Conjecture 6.12]{PP} fails at \(n=0\).
\end{corollary}
\begin{proof}
By \cite[Proposition 6.14(1)]{PP}, the set $\mathcal S$ represents infinitely many concordance classes. Theorem \ref{thm:main} applies to every member. Theorem 3.8 of \cite{PP} would force $\psi(K,P)=0$ for the rational Lagrangian of any homology-ribbon one-solution, a contradiction. Their Lemmas 3.2 and 3.4 imply the exclusions for homotopy-ribbon one-solvability and $\mathcal F_{0.5,1}$. Theorem C and Proposition 6.14(2) of \cite{PP} exclude all zero-solvable derivatives: their obstruction is to vanishing triple linking numbers on every derivative, not merely on one chosen surface. Finally Proposition 6.14(4) provides a member of $\mathcal S$ outside $\F_{1.5}$. The consequence concerning derivatives is also stated in \cite{Mem}; here it follows from the direct construction of Theorem \ref{thm:main}.
\end{proof}

\begin{remark}
Corollary \ref{cor:PP} gives a strict distinction for \emph{solutions}, not a separation of slice disk categories. Every genuine slice disk supplies solutions at all levels of the ordinary filtration, regardless of ribbonness. Our examples have no homotopy-ribbon disk by the cited obstruction, but their ordinary one-solvability does not prove sliceness. The role of enlarging the exterior module in Section \ref{sec:formal} is precisely to allow a proper boundary image. This is why it can evade the obstruction without disproving the slice-ribbon conjecture.
\end{remark}

\section{An effective bound for the constructed solution}\label{sec:bound}
The proof is constructive but does not optimize the genus of the inserted surfaces. We record a uniform bound in terms of the finite marked input data. This records the complexity of the explicit method, not an invariant of the knot, and does not bound the genera of individual geometric duals or a handle decomposition of the solution.

Choose the initial surfaces and a polynomial \(f\) as in Lemma \ref{lem:f}. Let \(h\) be their total genus and let
\[
 L=\sum_{i,(a,b)}(\norm{\ell_i(a)}+\norm{\ell_i(b)})
\]
for the chosen finite integral formal longitude lifts. Here the norm of a Laurent column or polynomial is the sum of the absolute values of its coefficients. Let \(d=\deg f\) and \(F_0=\norm f\). For \(d\ge 1\), define
\begin{align*}
 B_0&=2^{d+1}F_0,& P_0&=(F_0B_0)^d,& Q_0&=P_0^2,\\
 C_0&=dP_0B_0^{2d-1},&
 K_0&=(2^{d+1}+1)Q_0 C_0+2^{d+1} F_0 C_0^2 .
\end{align*}
When \(d=0\), we have \(f=1\) and set \(F_0=Q_0=K_0=1\). Put
\begin{align*}
 H_0&=h Q_0+K_0(L+2h)^2,\\
 L_0&=Q_0^2 L+(Q_0 F_0+1)K_0(L+2h)^2,\\
 T_0&=(L_0+2H_0)^2 .
\end{align*}

\begin{theorem}\label{thm:effective}
For the marked input above, there is a one-solution obtained by the direct construction for which
\[
 b_2(W_1)\le 2(H_0+L_0+6T_0).
\]
\end{theorem}
\begin{proof}
First make the resultant identity effective. For \(d\ge1\) take \(N=d\) in Lemma \ref{lem:resultant}. The polynomial \(b(x,z)\) has coefficient norm at most \(B_0\), with \(z\)-degree at most \(d\) and \(x\)-degree at most \(2d\). Indeed the substitutions and multiplication by monomials do not increase coefficient norm, and the binomial \((x-1)^d\) has norm \(2^d\). Each of the \(d\) shifted rows of \(f\) in the Sylvester determinant has norm at most \(F_0\), and each of the \(d\) remaining rows at most \(B_0\). Estimating the determinant by the product of the row sums gives
\[
 \norm{p}\le P_0,\qquad \deg_x p\le2d^2,\qquad \norm{q}\le Q_0.
\]
The same row-sum estimate on each cofactor gives norm at most \(B_0^{2d-1}\), so the adjugate coefficients \(u,v\) used in Lemma \ref{lem:resultant} have norms at most \(dB_0^{2d-1}\). In \(\mathcal R\) write
\[
 q(x)=A_x f(z)+D_x H(x,y),\qquad
 q(y)=A_y f(z)+D_y H(x,y)
\]
by multiplying the Sylvester identity by \(p(x^{-1})\) and then interchanging \(x,y\). The four coefficient norms are at most \(C_0\), since the monomial \((xz)^d\) does not enlarge the norm. A direct expansion yields
\begin{align*}
 q(x)q(y)q(z)
 &=f(x)q(x)\big[(y-1)^dD_yq(z)\big]\\
 &\quad+f(y)q(y)\big[(x-1)^dD_xq(z)\big]\\
 &\quad+f(z)q(z)\big[q(x)A_y
       +(x-1)^d f(y)(A_xD_y-A_yD_x)\big].
\end{align*}
The sum of the norms of the three bracketed Laurent polynomials is bounded by \(K_0\). Norms here can be taken on the displayed Laurent representatives before any quotient reduction; the equality itself is in \(\mathcal R\). If \(d=0\), use \(q=1\) and a unit coefficient in the first bracket, with the other two terms zero.

After signed parallel copying, the total genus is at most \(hQ_0\) and the total formal longitude norm at most \(Q_0^2L\). Every copy contributes the old pair with the longitude multiplied by \(q\) and translated, and the number of copies is at most \(Q_0\). The spin bits cost at most one extra tensor term per slot: the number of signed basis tensors in one initial pair is at most
\[
 (\norm{\ell_i(a)}+1)(\norm{\ell_i(b)}+1).
\]
The sum is at most \((L+2h)^2\). The repeated-slot conversions in Corollary \ref{cor:relation_terms} treat \(\eta\) terms without additional coefficient growth. The effective three-slot identity therefore gives at most \(K_0(L+2h)^2\) signed terms, each with relation slot \(\pm t^k q f\mu_i\) and two signed basis slots. These are eliminated by one torus per term; the two formal longitude lifts on the torus have joint norm at most \(Q_0 F_0+1\). At this point the genus and total longitude norm are bounded by \(H_0,L_0\), respectively.

Normalizing the sections to remove own-root coefficients does not increase longitude norm. The sum of absolute coefficient upper bounds of all rooted triple, pair and singleton terms is then at most \(T_0\). Choose a reference root in each pair or triple orbit, and transfer the coefficients from the others to it in units (modulo two for pairs). At most \(T_0\) transfers are needed. Each uses at most two tori and at most four unit longitude labels; a bead sphere adds no genus. Thus the total genus is at most \(H_0+2T_0\) and the total longitude norm at most \(L_0+4T_0\). Finally the surjectivity step in Lemma \ref{lem:cuts} uses at most one torus per distinct non-root label already appearing in the rooted longitude data. The count of those labels is at most the current total longitude norm. The final genus is therefore bounded by \(H_0+L_0+6T_0\). The geometric dual resolution changes no second Betti number after the replacement, so the Euler and rank computation in Section \ref{sec:finish} proves the bound.
\end{proof}

\begin{remark}
The bound is deliberately coarse. The input is the specified derivative filling with chosen finite longitude lifts, not just the crossing number or Seifert genus of the knot. No optimization over such lifts is asserted. In particular the proof is independent of a monicity assumption for \(f\). Exact small-degree checks of the determinant, adjugate and coefficient inequalities are optional supplementary arithmetic examples. The replay code, expected outputs, and instructions for running the checks in Python with SymPy may be downloaded from the Zenodo record \href{https://doi.org/10.5281/zenodo.25928747}{doi:10.5281/zenodo.25928747}. The general proof above needs no computer calculation.
\end{remark}

\section*{Acknowledgment and data availability}
The author formulated the research objectives and directed the exploration, the identification of mathematical implications, the presentation, and the critical review of the argument. OpenAI's ChatGPT (GPT-6.3 Astra) was used to develop the initial proof and its revised direct construction. GPT-6.2 Astra was used in a separate review session for an independent, adversarial audit of the proof. Further ChatGPT-assisted symbolic checks, proof refinements, and manuscript revisions were performed. These internal reviews are not a substitute for independent expert mathematical review; no formal verification or external referee certification of the entire proof is claimed.

The optional arithmetic supplement, including exact finite checks of the resultant identity and coefficient bounds, replay code, and the corresponding manuscript source and PDF, is associated with the Zenodo record \href{https://doi.org/10.5281/zenodo.25928747}{doi:10.5281/zenodo.25928747}. The general proof is self-contained and does not rely on the numerical examples or any external computational dataset.

\end{document}